\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\sha}[1]{\allowbreak\texttt{\footnotesize #1}\allowbreak}
\author{Greg D. Partin\\Emergent Physics Lab\\
\small \href{https://orcid.org/0009-0004-0327-6528}{ORCID 0009-0004-0327-6528}}
\date{January 4, 2027 --- Version 1.0}
\title{Exact critical-point geometry of the C19 spatial symbol\\
\large A Lean-verified Van Hove classification and finite spectral census}
\begin{document}\maketitle
\begin{abstract}
For the dimensionless static spatial symbol of the fixed weighted C19 stencil, we establish the exact range $[0,64]$, including complete equality criteria for its lower and upper edges. Factored first derivatives yield a complete classification of stationary points modulo the three reciprocal periods: 28 distinct phase classes, six curvature types, and five critical values $0,48,54,56,64$. All nine second partial derivatives give a symmetric Hessian. Its characteristic-polynomial roots, counted with multiplicity, are computed exactly for each type; every critical Hessian is nondegenerate. The numbers of critical classes with zero, one, two, and three negative roots are respectively $2,11,12,3$. Every periodic grid with side length a positive multiple of twelve represents exactly those 28 stationary classes. A separate uniform $6^3$ grid has 216 scalar labels at thirteen distinct symbol values; its exact histogram gives mean $48$, variance $144$ and third central moment $-2688$. These results are machine-checked in Lean 4 against the pinned C19Core and Mathlib sources. The existing cosine identity and upper bound are credited to earlier quantum-speed-limit work. The contribution is the complete static, model-specific critical-point geometry and finite label arithmetic, not a proof of a continuum density-of-states singularity, empirical dispersion, particle dynamics or physical multiplicity.
\end{abstract}

\section{Scope and the native spatial symbol}
Van Hove's classical work relates stationary points of periodic elastic-frequency functions to singular behavior of frequency distributions \cite{vanhove}. That connection motivates identifying the exact stationary geometry of a periodic symbol before attempting a density-of-states calculation. Here the carrier is the native, dimensionless scalar spatial symbol alone, not a measured frequency or the spectrum of a full interacting time-evolution operator. Its model-specific stationary values are candidates for later spectral analysis, not an established continuum density law.

The C19 stencil consists of a central site, six face offsets of weight two and twelve edge offsets of weight one. The central site is the reference in a difference and contributes no additional bond term. For the set $D$ of eighteen directed nonzero offsets, let $w_d=2$ for a face offset and $w_d=1$ for an edge offset. The imported native definition is
\begin{equation}
 \lambda(k)=\sum_{d\in D} w_d\,|1-\exp(i\,k\cdot d)|^2,
 \qquad k=(x,y,z)\in\R^3 . \label{eq:native}
\end{equation}
No coefficient is fitted and the underlying action is not modified. We take the exact C19Core symbol \texttt{LeanDirac.c19TransportSymbol} at its pinned source \cite{core}. In terms of $a=\cos x$, $b=\cos y$, $c=\cos z$, the verified identity is
\begin{equation}
 \lambda(x,y,z)=48-8(a+b+c+ab+ac+bc). \label{eq:cosine}
\end{equation}
The factor 48 is twice the total directed weight $6\cdot2+12\cdot1=24$. Expanding $|1-e^{i\theta}|^2=2-2\cos\theta$ and summing opposite face and edge offsets gives (\ref{eq:cosine}). The closed form, upper bound 64 and an attaining example were already established in the related quantum-speed-limit derivation \cite{qsl,qslpool}. The owner proof adapts its small cosine proof body at the current C19Core pin, rather than importing a second historical dependency lock. These are prior results, not claims of new mathematical discovery. A separate Weyl proof addresses ordered small-frequency mode counting \cite{weyl}; it is not the stationary-point census studied here.

Equation (\ref{eq:cosine}) is symmetric in the three cosine coordinates, even in each real phase coordinate, and $2\pi$-periodic in every axis. Our domain for class counting is the reciprocal torus $\R^3/(2\pi\Z)^3$. The formal implementation uses a phase equivalence proved identical to integer period differences rather than constructing a new global torus manifold API.

\section{Exact static band and equality cases}
The polynomial in (\ref{eq:cosine}) admits the nonnegative decomposition
\begin{equation}
 \lambda=8\big[(1-a)+(1-b)+(1-c)+(1-ab)+(1-ac)+(1-bc)\big].
\end{equation}
On the cosine cube $[-1,1]^3$, each summand is nonnegative. The first three terms show that $\lambda=0$ holds precisely when $a=b=c=1$; there is one such phase class on the reciprocal torus.

To characterize the upper boundary, put $u=(a+1)/2$, $v=(b+1)/2$, $w=(c+1)/2$. Then $u,v,w\in[0,1]$ and the exact multi-affine vertex expansion is
\begin{align}
 \frac{64-\lambda}{16}={}&4uvw+(1-u)vw+u(1-v)w\\
 &+uv(1-w)+(1-u)(1-v)(1-w). \label{eq:upper}
\end{align}
Every term is nonnegative. Setting this sum to zero and analyzing the zero factors yields only $(u,v,w)=(1,0,0),(0,1,0),(0,0,1)$. Equivalently $\lambda=64$ holds exactly at cosine corners with two negative entries and one positive entry. Thus no edge or face of the cosine cube supplies an unclassified flat upper-bound set.

The values are not merely bounded by the two endpoints. Restriction to $k=(0,t,t)$ gives
\begin{equation}
 \lambda(0,t,t)=72-8(\cos t+2)^2 .
\end{equation}
For every $e\in[0,64]$, choose $\cos t=\sqrt{(72-e)/8}-2$, which is in $[-1,1]$. This yields $\lambda(0,t,t)=e$. The corresponding Lean theorem is the set equality
\begin{equation}
 \operatorname{range}(\lambda)=[0,64].
\end{equation}
The endpoints and the complete interval concern the scalar spatial symbol, without any rest-mass, temporal frequency or physical-unit conversion.

\section{Complete stationary phase classification}
The owner formalization proves actual one-variable derivatives of the native symbol, giving
\begin{align}
 \partial_x\lambda &=8\sin x(1+b+c),\\
 \partial_y\lambda &=8\sin y(1+a+c),\\
 \partial_z\lambda &=8\sin z(1+a+b). \label{eq:grad}
\end{align}
A critical point means that all three partials vanish. Since $\sin x=0$ if and only if $a\in\{-1,1\}$, stationarity is equivalent to three factored alternatives:
\begin{equation}
 (a\in\{-1,1\}\ \text{or}\ 1+b+c=0),
\end{equation}
and its cyclic counterparts. Call the cosine values $\pm1$ endpoints. The case analysis is exhaustive:
\begin{itemize}
 \item If all three cosines are endpoints, all gradients vanish, yielding eight cosine corners.
 \item Exactly two endpoints and one interior cosine cannot occur: the interior coordinate would require $1+a+b=0$, which fails for each pair $a,b\in\{-1,1\}$.
 \item Exactly one endpoint and two interior cosines force the endpoint to be $-1$ and both other cosines to be zero. Indeed if the endpoint were $+1$ the linear relations would require an interior value $-2$.
 \item If none is an endpoint, the three linear equations $1+b+c=1+a+c=1+a+b=0$ force $a=b=c=-1/2$.
\end{itemize}
Conversely each listed pattern satisfies the factored gradient. The result is not derived only from a sample grid: the theorem \texttt{critical\_iff\_cosine\_pattern} is over arbitrary real $(x,y,z)$.

Cosines alone do not classify phase classes: $+\pi/2$ and $-\pi/2$, for example, have equal cosines but distinct sines. The exact equivalence
\begin{equation}
 (\cos x,\sin x)=(\cos y,\sin y)
 \quad\Longleftrightarrow\quad x-y\in 2\pi\Z
\end{equation}
allows a unique representative from the six labels $0,\pi,\pm\pi/2,\pm2\pi/3$ in each critical coordinate. The formal code proves existence and uniqueness of the triple of phase labels, and that every accepted triple is stationary. The case counts are eight corners, $3\cdot2^2=12$ one-endpoint classes, and $2^3=8$ all-interior classes: $28$ in total. These count distinct points modulo reciprocal periods, not physical states or energy eigenvalue degeneracies.

\section{Hessian root multisets and Morse indices}
All nine second partial derivatives are verified by differentiating the factored expressions in (\ref{eq:grad}). For example,
\begin{equation}
 H_{xx}=8a(1+b+c),\qquad H_{xy}=H_{yx}=-8\sin x\sin y,
\end{equation}
with cyclic analogues. The resulting real $3\times3$ Hessian $H$ is symmetric. Its characteristic determinant $\det(tI-H)$ is expressed solely in terms of the three cosines by using $\sin^2 x=1-a^2$ (and cyclic analogues); the determinant is invariant under permutation of the axes. The Lean proof identifies it with the matrix's actual characteristic polynomial and computes the root multiset, not simply the support of its spectrum. This distinguishes repeated roots from a single root of the same numerical value.

At the corners the mixed derivatives vanish, so the diagonal gives the three curvature roots. When one cosine is $-1$ and the others are zero, the corresponding diagonal entry is $-8$ and the remaining two-by-two block has diagonal zero and off-diagonal $\pm8$. It follows that its roots are $-8$ and $8$. At the all-interior pattern the diagonal entries vanish and the mixed entries have absolute value $6$; sign changes of the axes preserve the characteristic determinant $(t+12)(t-6)^2$. The exact classification is collected in Table~\ref{tab:critical}; the code enumerates phase classes but calculates each Hessian determinant symbolically by the preceding identities.

\begin{table}[ht]\centering\small
\caption{Complete stationary census. Coordinates are cosine patterns, up to permutation. Root multiplicities refer to the actual characteristic polynomial; class counts refer to distinct reciprocal phases. The index counts negative roots with multiplicity.}
\label{tab:critical}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Cosine type & $\lambda$ & Curvature roots & Classes & Index\\
\midrule
$(1,1,1)$ & 0 & $24,24,24$ & 1 & 0\\
$(-1,-1,-1)$ & 48 & $8,8,8$ & 1 & 0\\
$(-1,1,1)$ & 48 & $-24,8,8$ & 3 & 1\\
$(1,-1,-1)$ & 64 & $-8,-8,-8$ & 3 & 3\\
$(-1,0,0)$ & 56 & $-8,-8,8$ & 12 & 2\\
$(-1/2,-1/2,-1/2)$ & 54 & $-12,6,6$ & 8 & 1\\
\bottomrule
\end{tabular}
\end{table}

Every critical Hessian is nonsingular: none of the above roots is zero. The index $i$ is the count of negative characteristic roots, with multiplicity. This is the Morse index of each nondegenerate stationary Hessian. The positive-definite curvature at the all-negative corner is a separate type from the one-negative-corner saddle, although both occur at $\lambda=48$. Thus there are six types but precisely five critical values, with respective class counts
\begin{equation}
 \begin{array}{c|rrrrr}
 e&0&48&54&56&64\\ \hline
 \#&1&4&8&12&3 .
 \end{array}
\end{equation}
Each value is attained at a stationary point, and no other critical value occurs. The index census is $(2,11,12,3)$, with alternating sum $2-11+12-3=0$. This exact arithmetic agrees with the familiar alternating count expected for a three-torus; the formal proof is a concrete census, not an invocation or new formalization of the general Morse-theoretic identity or a continuum singularity formula.

\section{Finite periodic realizations and weighted moments}
\subsection{Exact critical representatives on twelve-divisible grids}
Let $L$ be a positive integer and take the uniform periodic labels $j\in\{0,\ldots,L-1\}$ in each axis with angle $2\pi j/L$. When $L=12m$ for any positive integer $m$, the six allowed phases have integer residues: for $L=12$ they are $0,6,3,9,4,8$, respectively. Scaling each residue by $m$ represents the corresponding phase on the refined grid. Injectivity of phase equivalence for grid labels and unique classification show that the actual real-coordinate critical-label set is exactly the image of the 28 phase codes. Hence its cardinality is exactly 28 for every positive multiple of twelve. This is stationarity of the continuous native symbol evaluated at those grid labels, not stationarity defined by an arbitrary discrete finite difference.

\subsection{A separate $6\times6\times6$ exact histogram}
For the six-grid, every one-axis cosine is a rational number in the list $(1,1/2,-1/2,-1,-1/2,1/2)$, so the native symbol value can be computed exactly using (\ref{eq:cosine}). This grid is not claimed to realize the full 28-class critical census. It serves a different purpose: a finite uniform spectral label distribution. For rational $e$, define $N_6(e)$ to be the number of the $6^3=216$ labels whose symbol equals $e$. All thirteen nonzero multiplicities and the absence of any other support are proved exactly; the rational table is linked to the real native symbol, not left as a surrogate computation.

\begin{table}[ht]\centering\small
\caption{Exact six-grid scalar label multiplicities. The total is 216; normalized weight is $N_6(e)/216$.}
\label{tab:grid}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$e$ & 0 & 12 & 22 & 30 & 36 & 42 & 46\\
$N_6(e)$ & 1 & 6 & 12 & 8 & 6 & 24 & 24\\
\midrule
$e$ & 48 & 52 & 54 & 58 & 60 & 64 & \\
$N_6(e)$ & 4 & 18 & 68 & 24 & 18 & 3 & \\
\bottomrule
\end{tabular}
\end{table}

For every rational-valued function $f$ on the rational energies, rather than only for a fixed small polynomial, the verified finite-sum grouping identity is
\begin{equation}
 \sum_{q\in\{0,\ldots,5\}^3} f(\lambda_6(q))
 =\sum_{e\in\operatorname{supp}N_6}N_6(e)f(e),
\end{equation}
where $\lambda_6$ denotes the rational code equal to the native value. The normalized raw moments $M_n=216^{-1}\sum_q\lambda_6(q)^n$ obey the exact comparison with the real native moments. In particular
\begin{center}\small
\begin{tabular}{@{}rr@{\qquad}rr@{}}
\toprule
$n$ & $M_n$ & $n$ & $M_n$\\
\midrule
0 & 1 & 4 & 6,888,384\\
1 & 48 & 5 & 373,874,688\\
2 & 2,448 & 6 & 20,508,580,608\\
3 & 128,640 & &\\
\bottomrule
\end{tabular}\end{center}
Hence $M_2-M_1^2=144$. The central moments of orders one through four are $0$, $144$, $-2688$, and $105408$; the variance and third central moment also have direct native real-valued Lean theorems. These are exact rational finite-label statistics, not an empirical distribution, thermodynamic limit, integral over continuous reciprocal space, or continuum moments inferred from the finite grid. In particular the sixth finite moment must not be interpreted as a continuum sixth moment without a separate convergence or quadrature theorem.

\section{Formal certificate and reproduction}
The source is \href{https://github.com/gpartin/LeanVanHoveDerivation/tree/ec17e1b55713cb921454ef6c36102458b46bb3a9}{gpartin/LeanVanHoveDerivation}, exact verified revision
\begin{center}\sha{ec17e1b55713cb921454ef6c36102458b46bb3a9}.\end{center}
The pinned environment is Lean 4.37.0, C19Core \sha{8a93eee2bf11813d8aabc2bec2dac035f96df7a2}, and transitive Mathlib \sha{b19a33db3379b26e9dd8e640ee93c4f0548fca0a}. The owner does not import a separate Tau Ceti lock. Mathlib supplies the standard trigonometric derivatives, matrix characteristic polynomial, and finite arithmetic machinery. These are used rather than treated as new mathematical work.

The \href{https://github.com/gpartin/LeanVanHoveDerivation/actions/runs/53563659777}{direct-main hosted proof run 53563659777} passed on the exact revision: 7,663 build jobs, nine audited production modules including the root import, and 175 explicit theorem axiom reports with no dependencies beyond Lean's standard foundations (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The complete compiled environment is audited for unapproved axioms. The independent exact arithmetic red-team regenerates the directed offsets, checks trigonometric products in exact algebra, independently enumerates phase classes and computes determinants by signed permutations, then reproduces the six-grid histogram and moments. Its finite tests complement but do not replace the universal Lean classification. The owner workflow uses these exact commands after resolving pinned dependencies:
\begin{verbatim}
lake build LeanVanHoveDerivation
lake env lean Audit.lean
python redteam.py
\end{verbatim}
The repository's local shared-build procedure must be respected; the hosted workflow is the independent reproduction reference. The build preserves the exact tracked dependency files. This manuscript reports owner-verified proof status; it does not report LeanPool acceptance for the Van Hove project. The older quantum-speed-limit proof is independently accepted, as cited above.

\begin{quote}\small\raggedright
Selected declarations (all in namespace \texttt{VanHove}):

\textbf{Symbol/Band/BandSupport:} \texttt{native\_symbol\_cosine}, \texttt{native\_minimum\_iff}, \texttt{native\_maximum\_iff}, \texttt{native\_symbol\_range}.

\textbf{Critical/Phases:} \texttt{hasDerivAt\_native\_first}, \texttt{critical\_iff\_cosine\_pattern}, \texttt{critical\_unique\_code}, \texttt{represented\_phase\_is\_critical}.

\textbf{Hessian/Census:} \texttt{hessian\_is\_second\_partials}, \texttt{critical\_hessian\_nonzero\_det}, \texttt{codeOrbit\_charpoly\_roots}, \texttt{critical\_native\_root\_multiset}, \texttt{critical\_class\_census}, \texttt{alternating\_index\_count}.

\textbf{BandSupport/DiscreteSpectrum:} \texttt{finite\_grid\_exact\_critical\_count}, \texttt{sixGridSupport\_exact}, \texttt{sixGrid\_native\_multiplicity\_formula}, \texttt{sixGrid\_weighted\_sum}, \texttt{sixGridMoment\_correct}, \texttt{sixGrid\_native\_variance}, \texttt{sixGrid\_native\_third\_centered}.
\end{quote}

\section{Conclusion and limits}
The verified results establish a complete static reciprocal-space classification for the specified weighted C19 symbol. Exact band support, nondegenerate stationary classes, distinct curvature types at the same critical value, and finite-grid weights are properties of the unchanged model stencil, not fitted approximations. The classical connection of stationary dispersion surfaces to Van Hove singularities is prior mathematics. We identify the exact geometric and finite arithmetic inputs for a future density-of-states analysis without claiming to have established a continuum pushforward density, singularity coefficients, or their measurement. Nor do the static roots establish a physical ruler or clock, dynamics, interactions, particle counts, polarization multiplicities, or a universal physical law.

\section*{Acknowledgments and declaration}
This research is human-directed and AI-assisted. AI assistants contributed Lean implementation, refactoring, verification support and manuscript preparation. The formal statements and exact source pins delimit the mathematical claims. Owner CI is neither experimental validation nor journal peer review. No new experimental data are reported. This manuscript is licensed under Creative Commons Attribution-NonCommercial-NoDerivatives 4.0 International (CC BY-NC-ND 4.0); the separate Lean software retains its MIT license.

\end{document}